\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Exact reachability from PPT Bose extensions},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\theoremstyle{definition}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\sym}{\operatorname{Sym}}
\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Exact reachability from PPT Bose extensions]{Exact reachability from PPT Bose extensions}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 13, 2026}
\keywords{Bose symmetry, real Nullstellensatz, local filtering, LOCC}
\begin{document}

\newcommand{\one}{\mathbf{1}}
\newcommand{\kk}{\mathbf{k}}
\newcommand{\nn}{\mathbf{n}}
\newcommand{\PP}{\mathcal P}
\newcommand{\Bose}{\mathcal B}
\newcommand{\PPt}{\mathcal F}
\newcommand{\aff}{\operatorname{aff}_{\RR}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ten}{\otimes}

\begin{abstract}
Suppose the parties receive one register each from a state with
a specified number of symmetric copies at each site, positive under
every partial transpose of the individual copies. The input spaces
and state can be chosen freely. We prove that exact deterministic
preparation by local operations and classical communication has
the same set of targets as a product of local projections with any
positive success probability. One extra dimension per site suffices
for projection. We give a finite semidefinite test on the target
spaces and their powers. For sufficiently many copies, uniformly
in the target, the answer is membership in the real affine span
of the separable states in its minimal PPT face. The threshold
follows from the effective real Nullstellensatz. We also classify
the dimensions and copy counts for which the attainable set is closed.
\end{abstract}
\maketitle

\section{A choice of source and a prescribed output}

Suppose a local filtering experiment succeeds with probability
$p>0$. Independent repetition makes its failure probability small.
Even a tiny failure probability can matter for exact preparation.
For the sources studied here the failure output can be chosen in
the right face. A finite number of trials then suffices for exact
preparation after forgetting the public record.

All spaces are complex and finite dimensional. Fix target spaces
$H_i$ of dimensions $d_i\ge1$ and counts $k_i\ge1$ for $i\in[m]$,
$m\ge1$. Write $\Gamma_C$ for partial transpose on slots in $C$
in fixed orthonormal bases, and $[v]=vv^*$. Let $\PP$ be the set
of density matrices on $\bigotimes_i H_i$ that are positive under
every partial transpose, abbreviated fully PPT. All families of
cuts include the empty set.

For input spaces $E=(E_i)$ let $\Bose_{\kk}(E)$ consist of
density matrices $X$ supported on $\bigotimes_i\sym^{k_i}E_i$
such that $X^{\Gamma_C}\succeq0$ for \emph{every subset of the
individual slots}. This is Bose support. Permutations of the slots
at a site separately fix the row and column indices. For
$0\le n_i\le k_i$, $X_{\nn}$ denotes the reduction retaining the
first $n_i$ slots at each site. The resource given to the parties
is only $X_{\one}$.

\begin{theorem}\label{th:reach}
For a fixed density matrix $\tau$ and fixed counts the following
conditions are equivalent. The input is optimized separately in
each condition.
\begin{enumerate}
\item\label{it:proj} For $E_i=H_i\oplus\CC e_i$, local projection
onto the $H_i$ yields $\tau$ with positive probability from
$X_{\one}$ for some $X\in\Bose_{\kk}(E)$.
\item\label{it:sep} Some such resource in arbitrary finite input
dimensions yields $\tau$ with positive probability by a separable
operation, a trace-nonincreasing completely positive map with
product Kraus operators.
\item\label{it:det} Some such resource in arbitrary finite input
dimensions yields $\tau$ deterministically by local operations
and classical communication with a finite tree of public outcomes.
\end{enumerate}
The density in \eqref{it:det} is the joint output after forgetting
the transcript and auxiliary systems. The equivalent conditions
are given by the finite test in Theorem~\ref{th:test}.
\end{theorem}

Write $\mathcal A_{\kk}$ for the common set. Every such target
is fully PPT, since conjugating the corresponding local Kraus
operators preserves positivity at each cut. For $\tau\in\PP$ put
\[
 \PPt(\tau)=\{\sigma\in\PP:
   \ran\sigma^{\Gamma_J}\subseteq\ran\tau^{\Gamma_J}
                 \text{ for every }J\subseteq[m]\}.
\]
This is the minimal face containing $\tau$. It is a face by the
kernel rule for sums of positive semidefinite matrices, and one
can subtract a small positive multiple of any of its members from
$\tau$ while retaining all positivity constraints. Write
$\mathcal S$ for the convex hull of the pure product states.

\begin{theorem}\label{th:stab}
There is a finite $K$ depending only on the target dimensions
such that whenever every $k_i\ge K$,
\begin{equation}\label{eq:stable}
 \mathcal A_{\kk}=\bigcap_{\mathbf l\ge\one}\mathcal A_{\mathbf l}
  =\{\tau\in\PP:\ \tau\in\aff(\mathcal S\cap\PPt(\tau))\}.
\end{equation}
The affine hull of the empty set is empty.
\end{theorem}

\begin{theorem}\label{th:closed}
At every profile $\overline{\mathcal A_{\kk}}=\PP$.
Discard indices of target dimension one. The attainable set fails
to be closed precisely when both conditions hold below.
\begin{enumerate}
\item Some remaining count is at least two.
\item At least three sites remain, or two remain with dimension
product greater than six.
\end{enumerate}
The same classification holds for the unnormalized image of the
cone of PPT Bose operators under the projection in \eqref{it:proj}.
\end{theorem}

In particular every strictly PPT state belongs to every attainable
set. At an extreme PPT target the answer for a prescribed profile
is ordinary unfiltered extendibility. A separable state always
qualifies by copying each pure product in a decomposition.

\subsection*{Context and proof order}
The extension hierarchy of Doherty, Parrilo and Spedalieri
\cite{DPS,MP} concerns a given marginal. Their discussion of
stochastic local filtering \cite[Sec.~VIII]{DPS} already shows why
one should distinguish the input from its conditional output.
Navascu\'es, Owari and Plenio \cite{NOP} study approximation of
unfiltered marginals. Zeiss \cite[Lemma~9]{Z} gives a polynomial
moment formulation of the all-cuts test. We use the same positivity
of squares, together with a uniform degree theorem \cite{LPR}, to
decide eventual feasibility on singular faces. Success probabilities
and the cost of communication are separate questions. None of the
equivalences compares probabilities, source sizes or numbers of bits.
The finite test and preparation argument occupy Sections~2--5.
Section~6 proves stabilization. Only the classification in Section~7
uses the four finite rank calculations.

\section{A test on target powers}

For a subset $D\subseteq\{i:k_i\ge2\}$ set
$\nn=\one+\one_D$. For $J\subseteq[m]\setminus D$ let $G$ transpose
the second copy at each site of $D$ and the only copy at each site
of $J$. In the matrix of $\tau^{\Gamma_J}$ put the $D$ indices
first and write
\[
 L_{D,J}(\tau)_{ij\alpha,\beta}=
             (\tau^{\Gamma_J})_{i\alpha,j\beta}.
\]
Here $i,j$ are multi-indices on $D$ and $\alpha,\beta$ are on
the remaining sites. Reorder the rows to place each doubled pair
together. With $D=\varnothing$ this is $\tau^{\Gamma_J}$.

\begin{theorem}\label{th:test}
For $\tau\in\PP$, condition \eqref{it:proj} holds if and only if
there is $T\in\Bose_{\kk}(H)$ satisfying both
\begin{align}
 \ran T_{\one}^{\Gamma_J}&\subseteq\ran\tau^{\Gamma_J}
             &&(J\subseteq[m]),\tag{F}\label{eq:F}\\
 \ran L_{D,J}(\tau)&\subseteq\ran T_{\nn}^{\Gamma_G}
             &&(D,J\text{ as above}).\tag{L}\label{eq:L}
\end{align}
In particular the inclusions in \eqref{eq:F} are equalities.
\end{theorem}

For fixed $\tau$, \eqref{eq:F} is a system of linear support
constraints. In \eqref{eq:L} use the inequalities
\[
 T_{\nn}^{\Gamma_G}\succeq
          \epsilon L_{D,J}(\tau)L_{D,J}(\tau)^*.
\]
Maximize the common $\epsilon\ge0$ subject to these constraints.
If \eqref{eq:F} is infeasible reject. Otherwise $\epsilon=0$
is feasible and $\epsilon\tr(\tau^2)\le1$ by the empty pair of
sets. Compactness gives a maximum. It is positive exactly in the
stated range test by restriction to finitely many supports.
The distinction between zero and strictly positive is exact.
An approximate positive numerical optimum does not certify it.

\section{Why support passes to all the copies}

We prove necessity even for $E_i=H_i\oplus K_i$ with an arbitrary
finite discarded space. Use bases adapted to this splitting.
For $M\succeq0$ and a projection $P$,
\begin{equation}\label{eq:range}
 \ran(PMP)=P\ran M,\qquad
 \ran(\tr_{\rm new} M)=\sum_q C_q\ran M ,
\end{equation}
where $C_q$ contracts the traced slot against the $q$th basis vector.
Indeed $\ran(DD^*)=\ran D$, $\ran M^{1/2}=\ran M$, and the ranges
add under positive sums. In particular equality of two positive
ranges descends under partial trace.

Scale a successful source so its compressed one-register marginal
is $\tau$. Let $B_{\nn}$ be the compression of $X_{\nn}$ to the
target spaces on all retained slots. We claim, whenever every
$n_i\ge1$, that
\begin{equation}\label{eq:prop}
 \ran B_{\nn}^{\Gamma_C}
       =\ran (B_{\kk})_{\nn}^{\Gamma_C}
\end{equation}
for every cut $C$ of the retained slots. Here and below the
reduction on the right is taken without normalizing.

\begin{lemma}\label{lem:step}
For one additional slot at site $i$ the left range in
\eqref{eq:prop} equals the range obtained by compressing that
slot as well, taking the extended cut described below and tracing
the new slot.
\end{lemma}
\begin{proof}
Choose a retained slot at $i$ as anchor. Trace unwanted slots,
compress all spectators to their targets, and transpose the
spectators prescribed by $C$. Denote the resulting matrix by $Z$.
Make the transpose choices on the anchor and new slot opposite,
retaining the anchor's choice in $C$. This gives $Y\succeq0$.
Let $A$ be its principal block with both slots in $H_i$.

For a basis vector $e$ of $K_i$ let $S_e$ be the contribution to
$B_{\nn}$ from fixing the new slot to $e$ before transposition.
For target indices $p,q$ and spectator indices $\alpha,\beta$,
\[
    Y_{pq\alpha,ee\beta}=(S_e^{\Gamma_C})_{p\alpha,q\beta}.
\]
If the new slot is transposed, the entry is
$Z_{pe\alpha,eq\beta}=Z_{pe\alpha,qe\beta}$. If the anchor is
transposed it is $Z_{eq\alpha,pe\beta}=Z_{qe\alpha,pe\beta}$.
These independent column and row swaps use Bose support.
Each $S_e^{\Gamma_C}$ is positive by compression at the original
cut with new slot untransposed. By \eqref{eq:range} the target
parts of the columns of $Y$ belong to $\ran A$. Their contractions
at $q$ belong to $\ran\tr_{\rm new} A$. Thus
\[
 B_{\nn}^{\Gamma_C}=\tr_{\rm new} A+\sum_e S_e^{\Gamma_C}
\]
has exactly the range of its first term.
\end{proof}

Iterate the lemma. A transpose of a slot vanishes upon tracing out
that slot, and \eqref{eq:range} carries range equality back through
each trace. This proves \eqref{eq:prop}. Since $B_{\one}=\tau$,
$B_{\kk}$ is nonzero. Its normalization $T$ has Bose support and
all PPT cuts by local compression. Equation~\eqref{eq:prop} proves
\eqref{eq:F} with equality.

For \eqref{eq:L}, take the reduction $X_{\nn}$ for $D$ and apply
the cut $G$. Compress the rows to the target and use on the input
at each doubled site the vector $\sum_l\ket{l,l}$ on the full
enlarged pair. Use arbitrary target inputs elsewhere. At a doubled
site this gives the contraction
\[
    \sum_l X'_{pl\alpha,lq\beta}
            =\sum_l X'_{pl\alpha,ql\beta},
\]
with other transpose choices in $X'$. The right side traces the
extra slot. These column swaps commute across sites, giving
exactly $L_{D,J}(\tau)$. Positivity and \eqref{eq:range} put its
range inside $\ran B_{\nn}^{\Gamma_G}$. Now use \eqref{eq:prop}.
The same contraction without enlargement shows that
$L_{D,J}(T_{\one})$ always has range in $\ran T_{\nn}^{\Gamma_G}$.

\section{A one-dimensional enlargement}

We next prove sufficiency of Theorem~\ref{th:test}. The following
construction makes every reduced support available at the
appropriate occupation in a larger space.

\begin{lemma}\label{lem:fill}
For $T\in\Bose_{\kk}(H)$ there is a positive, possibly unnormalized
PPT Bose operator $U$ on $E_i=H_i\oplus\CC e_i$ whose successfully
compressed marginal is $c T_{\one}$ for some $c>0$.
For a cut splitting the $i$th group into $p_i$ untransposed and
$q_i$ transposed slots, its transposed range is the direct sum
over $0\le a_i\le p_i$, $0\le b_i\le q_i$ of
\begin{equation}\label{eq:occ}
     \ran R_{a,b},\qquad R_{a,b}=T_{a+b}^{\Gamma_b}.
\end{equation}
The summand consists of $a_i$ target slots in the first group
and $b_i$ in the second, the others in the vacuum $e_i$.
We use the isometric identifications by normalized symmetrization.
\end{lemma}
\begin{proof}
Every Hermitian operator supported on the product of symmetric
powers has a signed expansion
\[
       T=\sum_r s_r\bigotimes_i [v_{ri}]^{\ten k_i},
      \qquad s_r\in\RR,\quad\|v_{ri}\|=1 .
\]
Indeed, a Hermitian form annihilating all such powers gives the
zero polynomial, first on unit vectors and then by scaling on all
vectors. In symmetric monomial coordinates distinct entries multiply
distinct monomials in the variables and their conjugates. They
are independent by the invertible linear change from real and
imaginary coordinates. Real duality in finite dimensions gives
the expansion.

Use normalized area $\mu$ on the complex unit disk and replace each
local power in the expansion by
\[
        \int [v_{ri}+w e_i]^{\ten k_i}\,d\mu(w),
\]
independently over sites. This defines $U$. Its compressed marginal
has the desired constant $c=\prod_i\int(1+|w|^2)^{k_i-1}d\mu(w)$.

Fix the cut. All transposed terms act on the product of
$\sym^{p_i} E_i\ten\sym^{q_i} E_i$ and vanish on its orthogonal
complement. Decompose by the occupations $u=(a,b)$ in the
statement. Write
\begin{align*}
 z_u(v)&=\bigotimes_i(v_i^{\ten a_i}\ten\bar v_i^{\ten b_i}),
 &d_u&=\prod_i\sqrt{\binom{p_i}{a_i}\binom{q_i}{b_i}},\\
 m_u(w)&=\prod_i w_i^{p_i-a_i}\bar w_i^{q_i-b_i},
 &R_u&=\sum_r s_r[z_u(v_r)]\succeq0 .
\end{align*}
Here $R_u$ equals \eqref{eq:occ} by tracing unit factors. Its
positivity follows from the original PPT conditions. The vector
in a transposed integrand has component $d_u m_u(w)z_u(v_r)$.
Phase averaging kills entries between unequal differences $a-b$.

Within a fixed difference $\Delta$, take
$A_i=\min(p_i,q_i+\Delta_i)$ and $B_i=A_i-\Delta_i$.
For every $u$ in this block there is a linear map $H_u$ from
occupation $u$ to occupation $(A,B)$ satisfying
\[
  (H_u\xi)^*z_{A,B}(v)=
             \xi^*z_u(v)\prod_i\|v_i\|^{2(A_i-a_i)} .
\]
This is multiplication to a common bidegree in the monomial
bases, since $A_i-a_i=B_i-b_i$. On unit vectors the scalar factor
is one, so $H_u^*R_{A,B}H_u=R_u$. The quadratic form of the whole
difference block on a tuple of vectors $\xi_u$ is therefore
\[
  \int \left\|\sum_{u}d_u\overline{m_u(w)}
                  R_{A,B}^{1/2}H_u\xi_u\right\|^2
                                    \,d\mu^{\ten m}(w).
\]
This calculation handles the signs of the $s_r$. Vanishing of
the integral forces the vector polynomial to vanish on an open
polydisk. Its distinct monomials are independent. Thus every
coefficient vanishes, equivalently $\xi_u\in\ker R_u$ for every
$u$. The converse is immediate. Taking orthogonal complements
proves the claimed range decomposition for every cut.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:test}]
Suppose $T$ satisfies \eqref{eq:F} and \eqref{eq:L}. By
\eqref{eq:F} choose $\lambda>0$ small enough that
$Y=\tau-\lambda c T_{\one}$ is positive at every cut, where $c$
comes from Lemma~\ref{lem:fill}. Let $V_i:H_i\to\sym^{k_i}E_i$
insert a vector into one slot with vacuum elsewhere, summed over
the slots and divided by $\sqrt{k_i}$. Put $V=\bigotimes_i V_i$,
and
\[
        X_0=\lambda U+Z,\qquad
        Z=\Big(\prod_i k_i\Big)VYV^* .
\]
The successfully compressed marginal is $\tau$, since in $Z$ only
the first position on each side of every site survives.

Fix a cut as in Lemma~\ref{lem:fill}. In the split symmetric
space let $P$ project onto occupations with $a_i+b_i\ge1$ for
every $i$, and put $Q=I-P$ there. Denote the cut by $\Gamma$.
Inspect an entry of $Z^\Gamma$. At each site one position on
each side was occupied before the cut. If the positions were
both in the untransposed group the occupation is $(1,0)$ on
each side. If both were in the transposed group the occupation
is $(0,1)$ and $Y$ is transposed there. Otherwise there is
$(1,1)$ on one side and $(0,0)$ on the other. Thus $PZ^\Gamma P$
is a direct sum of positive multiples of partial transposes
of $Y$ and zero blocks.

In $PZ^\Gamma Q$ a nonempty set $D$ has $(1,1)$ on the row
side and $(0,0)$ on the column side. Elsewhere the occupations
agree and give a cut $J$ on the $(0,1)$ sites. In the normalized
coordinates these entries form a positive scalar multiple of
$L_{D,J}(Y)$. Indeed, the transposed column position at each
site of $D$ becomes the second row index and the untransposed row
position gives the first. The symmetric sums contribute just
the normalization factors. By \eqref{eq:L} and the contraction
for $T_{\one}$ at the end of Section~3, linearity puts those
columns in the reduced ranges \eqref{eq:occ} for the row
occupations. Consequently
\[
   \ran(PZ^\Gamma Q)\ \subseteq\
    P\ran U^\Gamma =\ran(PU^\Gamma P).
\]
The cross block $PU^\Gamma Q$ can be nonzero. Its range belongs
to this same space by \eqref{eq:range}. Since $\lambda>0$, the
positive block $P X_0^\Gamma P$ has range containing that of
$P X_0^\Gamma Q$.

Define a common filler
\[
  F=\sum_i [e_i]^{\ten k_i}\ten
       \bigotimes_{j\ne i}\int [x_j]^{\ten k_j}\,d\nu_j(x_j),
\]
placing factors in site order and using uniform probability on
the unit sphere of $E_j$. Its successful compression vanishes.
At each cut $F^\Gamma$ is positive with range precisely $Q$'s
space. For $j\ne i$, vectors $x_j^{\ten p_j}\ten
\bar x_j^{\ten q_j}$ span the split power by the same monomial
argument. The $i$th factor stays entirely in vacuum. Summing
over $i$ gives all occupations in $Q$.

It follows that $X_0+tF$ is positive after this cut for all
sufficiently large $t$. Indeed, for blocks $A,B,C$ of $X_0^\Gamma$
in order $PP,PQ,QQ$, the Schur condition on $\ran A$ reduces to
$C+tQF^\Gamma Q\succeq B^*A^+B$, where $A^+$ inverts $A$ on
its range and vanishes on its kernel. Use the largest threshold
over the finitely many cuts including the empty one. Normalize
by the trace. The unchanged successful compression before
normalization gives positive success.
\end{proof}

\section{Eliminating the failure outcome}

\begin{proof}[Proof of Theorem~\ref{th:reach}]
A finite public tree gives a separable operation after refining
the local maps on each fixed path into Kraus operators and then
forgetting the path. Independent shared randomness does not change
this implication for fixed spaces. Before imposing the trace bound, the
Choi matrices of completely positive maps with product Kraus
operators form a closed convex cone, since their trace-one section is
the convex hull of a compact set of product projectors, with each
party's input and output grouped. Thus \eqref{it:det} implies
\eqref{it:sep}.

Take a nonzero successful product Kraus branch in \eqref{it:sep}.
Rescale its local operators to contractions $K_i:E_i\to H_i$,
preserving the normalized output. Apply the isometry
\[
        x\longmapsto K_i x\oplus(I-K_i^*K_i)^{1/2}x
                     \quad\text{into }H_i\oplus E_i
\]
to every copy at that site. It intertwines slot permutations
and preserves each PPT condition by conjugating its matrix in the
transposed slots. Projection onto the target now gives the branch.
The necessity argument of Section~3 allowed arbitrary discarded
spaces. Sufficiency in Section~4 therefore realizes this normalized
branch with just one vacuum per site. Normalized outputs obtainable
that way are convex. For branch weights $w_j$ and new success
probabilities $p_j>0$, mix the new sources with weights proportional
to $w_j/p_j$. Conditioning restores exactly the required weights.
A finite Kraus list suffices by finite-dimensional convexity. This
proves \eqref{it:proj}.

Conversely let $T$ witness Theorem~\ref{th:test} and put
$\theta=T_{\one}$. By equality of the ranges in \eqref{eq:F},
for all sufficiently small $0<\epsilon<1$ the state
\[
             \tau'=\frac{\tau-\epsilon\theta}{1-\epsilon}
\]
is fully PPT and has the same ranges at every cut as $\tau$.
The same $T$ satisfies \eqref{eq:L} for $\tau'$ by linearity
and the last paragraph of Section~3. Thus a projection trial
for $\tau'$ succeeds with some $p>0$.

Prepare $N$ independent such trials and an independent reserve
with marginal $\theta$ using $T$. This is a single allowed
source after regrouping the local factors slot by slot. Each
slot permutation acts simultaneously on the corresponding factors
of all trials and the reserve, fixing the support pointwise.
Each individual-slot transpose of the grouped state is a tensor
product of admissible transposes. Its one-register marginal gives
the parties the independent inputs required.

Choose $N$ finite with $(1-p)^N\le\epsilon$. Test the trials,
communicate their success flags and select the first joint
success if one occurs. Its conditional density is $\tau'$.
Keep that selection with conditional probability
$(1-\epsilon)/(1-(1-p)^N)$, coordinated by one party. In every
other case use the untouched reserve. Forgetting the records
gives exactly $(1-\epsilon)\tau'+\epsilon\theta=\tau$.
This proves \eqref{it:det}.
\end{proof}

For an extreme point of $\PP$, \eqref{eq:F} forces $\theta=\tau$.
It follows that the maximum projection success probability is
either zero or one, with one attained by embedding an ordinary
extension. The argument with a reserve does not require the target
to be extreme.

\section{Stabilization via the real Nullstellensatz}

For tuples of local vectors write $p(u)=\bigotimes_i[u_i]$ and
$u^J$ for the product vector with precisely the factors in $J$
conjugated. A tuple of unit vectors is \emph{compatible} with
$\tau$ when $p(u)\in\PPt(\tau)$. Every separable member of this
face is a convex combination of compatible projectors, by the
face property.

\begin{proof}[Proof of Theorem~\ref{th:stab}]
Suppose first that $\tau=\sum_r b_r p(v_r)$ is a real affine
combination of compatible projectors. For any profile take
\[
      T=\frac{\sum_r |b_r|\bigotimes_i[v_{ri}]^{\ten k_i}}
                   {\sum_r|b_r|}.
\]
Compatibility proves \eqref{eq:F}. For each term with nonzero
coefficient the columns of $L_{D,J}(p(v_r))$ are multiples of
the product vector with doubled factors $v_{ri}\ten\bar v_{ri}$
on $D$ and conjugation on $J$ elsewhere. This is a summand
direction in $T_{\nn}^{\Gamma_G}$. The range of a positive sum
contains each such direction. Thus \eqref{eq:L} follows by
linearity, proving membership at every profile.

For necessity use a successful projection with input state $X$.
We recall the polynomial positivity argument. As in
Lemma~\ref{lem:fill}, write $X$ as a signed sum of product powers
of local unit vectors $x_i$. Average each tuple over independent
local phases, which leave the powers unchanged. Let $\mathcal L$
denote integration against this signed measure. It has mass one.
For every polynomial $h$ of total degree at most $\min_i k_i$ in
real and imaginary coordinates,
\begin{equation}\label{eq:squares}
                       \mathcal L(|h|^2)\ge0 .
\end{equation}
Indeed split $h$ according to differences of ordinary and conjugate
degrees at each site. Independent phase averaging adds the squared
moduli of the blocks. In each block take the maximum ordinary and
conjugate degrees at each site. The two maxima there occur together
because the difference is fixed. Their sum is at most $\min_i k_i$.
Multiply lower terms by powers of $\|x_i\|^2$ to reach that
bidegree. The resulting square is tested by a positive reduction
of a partial transpose of $X$, as in Lemma~\ref{lem:fill}. This
proves \eqref{eq:squares} and Cauchy--Schwarz within the degree
budget.

If the claimed affine condition fails, real linear algebra supplies
a Hermitian $W$ annihilating every compatible product projector
but with $\tr(W\tau)\ne0$. Indeed all these matrices have trace
one, so linear membership of $\tau$ would imply affine membership.
Define polynomials on unrestricted target vectors by
\[
 f(u)=\tr(Wp(u)),\qquad
 g(u)=\sum_{J\subseteq[m]}\|\Pi_{\ker\tau^{\Gamma_J}}u^J\|^2 ,
\]
with orthogonal projections $\Pi$. They are real polynomials
in $2\sum_i d_i$ variables of degree at most $2m$. The real
zero set of $g$ is contained in that of $f$ by normalization,
including the case of a zero factor. The polynomial $g$ is
nonzero, since otherwise every pure product projector is
compatible and these span the Hermitian operators.

Apply the effective real Nullstellensatz of Lombardi, Perrucci
and Roy \cite[Theorem~1.4.3 and Definitions~1.2.7--8]{LPR}.
For one equation and the displayed numbers of variables and
degrees there is a bound $B$, independent of the coefficients,
with a real polynomial identity
\begin{equation}\label{eq:null}
             f^{2e}+\sum_\ell q_\ell^2=h g,\qquad e\ge0 ,
\end{equation}
where $e$ is integral and each displayed term has degree at most
$B$. Take $K=\max(\lceil B\rceil,2m)$. No useful numerical scale
for this bound is asserted.

For all $k_i\ge K$, substitute $u_i$ equal to the projection of
$x_i$ onto $H_i$. This linear substitution preserves the degree
bounds. If the success probability is $t>0$ then
$\mathcal L(p(u))=t\tau$ by the one-copy reduction. Hence
$\mathcal L(g)=0$ while $\mathcal L(f)=t\tr(W\tau)\ne0$.
Write $g=\sum r^2$ using real and imaginary coordinates of its
projected vectors. Each nonzero $r$ is homogeneous of degree $m$
before substitution. Positivity gives $\mathcal L(r^2)=0$.
Since $g$ is homogeneous of degree $2m$ before substitution,
$\deg(hr)\le B-m$ for nonzero terms. Cauchy--Schwarz between
$r$ and $hr$ now yields $\mathcal L(hg)=0$.
Equation~\eqref{eq:null} gives $\mathcal L(f^{2e})=0$.
For $e=0$ this contradicts unit mass. For $e\ge2$ pair $f^e$
with $f^{e-2}$ to descend to $\mathcal L(f^{2e-2})=0$.
Iteration gives $\mathcal L(f^2)=0$, then $\mathcal L(f)=0$,
a contradiction. This proves the claim.
\end{proof}

The affine condition also says that for some separable
$\sigma\in\PPt(\tau)$ and some $b\ge0$, $\tau+b\sigma$ is
separable as an unnormalized operator. Collect the negative terms
of a signed table to see this, using $\sigma=\tau$ if there are
none. Conversely, normalization of $\tau+b\sigma$ keeps it in
the same face, giving the requisite affine decomposition.

\section{When the image fails to be closed}

\begin{proof}[Proof of Theorem~\ref{th:closed}]
The full-rank PPT states with every transpose positive definite
have the whole PPT set as their minimal face. They are attainable
by Theorem~\ref{th:stab}, since product projectors span. Mixing
any fully PPT target with white noise shows density. If every
nontrivial target count equals one, use the target itself,
appending pure powers for trivial sites. With at most one
nontrivial site, or two of product dimension at most six, full
PPT implies full separability \cite{HHH}. These cases give the
whole PPT set.

For the other cases, order a repeated site first. Use a subsystem
of ordered dimensions $(2,2,2)$, $(2,4)$, $(4,2)$ or $(3,3)$,
choosing the first possibility whenever there are at least three
nontrivial sites. Embed in coordinate subspaces and append pure
product states on unused sites. It suffices to exclude a witness
$T$ satisfying \eqref{eq:F} with two copies of the first site
and one each elsewhere in the selected subsystem. Indeed, trace
all other slots, using \eqref{eq:range} to preserve the inclusions.
The support at each selected slot is in the chosen coordinate
space by positivity and permutation symmetry. Compression there
is lossless. The targets below are real, so averaging $T$ with
its entrywise conjugate permits a real symmetric matrix.

For the three qubits use the normalized complementary projector
to the orthogonal products
\[
       0\ten1\ten+,\quad 1\ten+\ten0,\quad
       +\ten0\ten1,\quad -\ten-\ten- ,
\]
where the digits denote basis vectors and $\pm=e_0\pm e_1$.
For $(3,3)$ use the normalized complementary projector to
\[
    e_0\ten u,\quad u\ten e_2,\quad
    e_2\ten v,\quad v\ten e_0,\quad w\ten w,
\]
where $u=e_0-e_1,\ v=e_1-e_2,\ w=e_0+e_1+e_2$. These are
the Shifts and Tiles examples of Bennett et al.\ \cite{UPB}.
Both complementary projectors have trace four. Divide each by
four to obtain the state. The projectors are fixed by all cuts
and the displayed lists span their kernels.

For $(2,4)$ use Horodecki's example \cite[Eq.~(33)]{H} at
parameter $3/5$. In the lexicographic basis starting at zero,
\[
 26\tau=3\sum_{i=0}^2[e_i+e_{i+5}]+3[e_3]+[2e_4+e_7].
\]
Its kernel is spanned by $e_0-e_5,e_1-e_6,2e_2+e_4-2e_7$.
Transposing either site is conjugation of this matrix by reversal
on the four-dimensional factor, as seen on the entries. Thus
the state is PPT and the reversal gives the kernel for those
cuts. Swap sites for $(4,2)$.

Here are the full instructions for the integer rank check.
For every cut $C$ on the base sites, leave the extra copy
untransposed. For each displayed kernel vector $v$ at this cut,
insert any basis vector $e_s$ in the second slot, obtaining
$v_s$. Condition \eqref{eq:F} and positivity imply
\[
                      v_s^* T^{\Gamma_C}=0.
\]
Indeed the sum of the corresponding nonnegative diagonal forms
over $s$ is zero by the marginal constraint.

Index a basis string by its first two letters and the remaining
letters. Let $b(x)$ sort the first two letters and leave the
others fixed. Use one unknown for each unordered pair with
repetition of sorted strings. These are entries of $T$ in the
full product basis, constant under the two separate Bose swaps
and under global exchange of row and column. No square roots
enter. For every $C,v,s$ and column string $y$ start a zero row.
For every string $x$ in $v_s$ swap the letters of $x,y$ on the
cut, giving $x',y'$. Add $(v_s)_x$ to the coefficient of the
unordered pair $\{b(x'),b(y')\}$. Reduce each completed row
modulo 101 against the previous pivot rows in increasing column
order. Normalize each new pivot to one. The ranks are
\[
\begin{array}{c|rrr}
 \text{dimensions}&\#\text{sorted strings}&
                   \#\text{unknowns}&\rank_{\mathbb F_{101}}\\\hline
 (2,2,2)&12&78&78\\
 (2,4)&12&78&78\\
 (4,2)&20&210&210\\
 (3,3)&18&171&171
\end{array}
\]
A nonzero minor modulo 101 is nonzero over the reals. Thus $T$
would vanish in each case, contradicting unit trace. Together
with density this proves nonclosedness. For the cone, its trace-one
section is exactly the normalized attainable set. The full PPT
cone is closed in the positive cases, and in the other cases an
excluded trace-one limit already suffices.
\end{proof}

\subsection*{Reproduction and scope}
The scripts are in \nolinkurl{verify/}. The integer check is in \nolinkurl{obstruction_mod.py}.
An independent rational reduction using
\nolinkurl{check_minimal.py} and \nolinkurl{check_tiles.py}
gives intermediate dimensions $4,6,8,3$ in table order, with no
free coefficients left after the remaining cut equations.
A separate implementation in \nolinkurl{check.py} reconstructs the
matrices and verifies nonzero integer minors in both reductions.
Only Theorem~\ref{th:closed} uses this finite calculation.
The geometric test concerns existence of a source chosen for a
target. It assumes no ability to transform a prescribed resource
deterministically after a single successful filter.
Jon McBee directed this investigation. OpenAI Codex contributed
extensively to the mathematics, proof checks and writing. The text
is primarily AI-generated. No human verification or peer review
is claimed.

\end{document}